\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,graphicx,fancyhdr}
\usepackage[a4paper,left=24mm,right=24mm,top=24mm,bottom=23mm,headheight=14pt]{geometry}
\usepackage[hidelinks,pdfauthor={},pdftitle={Andante. Two filtered readings of Dirichlet prime windows}]{hyperref}
\pdfinfoomitdate=1 \pdftrailerid{}
\newcommand{\act}[2]{\clearpage\phantomsection\pdfbookmark[1]{#2}{pg#1}{\large\itshape #1}\par\vspace{2pt}{\LARGE #2}\par\medskip}
\newcommand{\subt}[1]{\par\smallskip{\large\bfseries #1}\par}
\newcommand{\fig}[2]{\begin{center}\includegraphics[width=.94\linewidth]{#1.pdf}\end{center}\vspace{-6pt}{\small #2\par}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ind}{\mathbf1}
\newcommand{\half}{\tfrac12}
\newcommand{\ii}{\mathrm i}
\newcommand{\RR}{\mathbb R}
\newcommand{\EE}{\mathbb E}
\newcommand{\Pos}[1]{[#1]_+}

\begin{document}
\pdfbookmark[1]{Main results}{main}
{\fontsize{37}{42}\selectfont Andante}\par
{\LARGE Two filtered readings of Dirichlet prime windows}\par
\medskip
{\large\itshape A fourth-step shear, an even kernel and a signed arithmetic input}\par
{\normalsize Karl Spencer-Buff \quad Michael K\"orner}\par
\bigskip\hrule\medskip
\textbf{Abstract.}
How many consecutive readings are needed to see the fastest pole when several poles have the same radius? We apply a slowly growing power of a normalized difference to prime sums. Two adjacent outputs recover the exponential rate at each fixed factorial modulus. The difference removes the principal mode exactly. Its coefficients have absolute sum one. A second construction uses even powers of a gamma residual. We prove direct one-sided estimates through any prescribed fixed multiple of the entrance scale, retaining the actual moving cutoffs. These direct estimates leave the infinite tail at fixed modulus open. We give two derivations of Dirichlet GRH with different arithmetic inputs. The first uses a signed estimate for the prime remainder and a choice of quadratic twist. The second uses a local bound derived in \emph{Opera} from Liu's interval comparison to obtain a two-sided estimate at every order.
\subt{The measurements}
We fix an integer $c\ge5$. Throughout, $p$ denotes a rational prime. We write
\[
 Q=c!,\quad d=\varphi(Q),\quad a=c-1,\quad R=c-\half,\quad
 q=R/a,\quad B=q^4,\quad\kappa=1-d^{-1}.
\]
For $k=4m$, $m\ge1$, we set $N_k=2^{\lceil6k/a\rceil}$ and define
\begin{equation}
 P_k=\frac{R^k}{(k-1)!}
 \sum_{\substack{c<p\le N_k\\p\not\equiv1\bmod Q}}
 \frac{(\log p)^k}{p^c},\qquad F_k=P_k-\kappa q^k,\qquad f_m=F_{4m}.
 \label{def}
\end{equation}
Here and below $[x]_+=\max(x,0)$. A fixed stage means a fixed $c$, hence a fixed list of residue classes. The allowed prime cutoff continues to move with $m$.

We denote the forward shift in $m$ by $E$ and set $T=(B-E)/(B+1)$. We choose positive integers $h_m\to\infty$ with $h_m=o(m)$, for example $\lceil\sqrt m\rceil$. Both readings in a pair use the same exponent.
\begin{equation}
 U_m=((T^{h_m}f)_m)^2+((T^{h_m}f)_{m+1})^2 . \label{U}
\end{equation}
\textbf{Theorem A.} Dirichlet GRH is equivalent to either of the following assertions, each required at arbitrarily large fixed integers $c$.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item $\sup_{4\mid k,\ k\ge4} F_k<\infty$ \emph{(our Andante criterion, (26) in extract V)}.
\item $\liminf_{m\to\infty} U_m<\infty$ \emph{(two filtered outputs)}.
\end{enumerate}
Each pair uses $h_m+2$ original rows. Because $T$ annihilates $(B^m)$, the same $U_m$ is obtained directly from $(P_{4m})$ without a totient evaluation. Sections 1--4 prove the equivalence. Sections 5--6 give the direct range. Section 7 and the Addendum give separate transfers. Their inputs are unnecessary for Theorem A. Section 8a reduces the arithmetic target to a positive cubic integral on two adjacent intervals. Section 9 tests the order of quantifiers.

\act{01}{The shear and its missing boundary value}
\subt{Which part of the elliptic calculation transfers?}
We write $N(t)=\left(\begin{smallmatrix}1&t\\0&1\end{smallmatrix}\right)$. At a good prime $\ell$ of an elliptic curve, we set $n_\ell=\ell+1-a_\ell$. Multiplication by
$P_\ell(s)=1-a_\ell\ell^{-s}+\ell^{1-2s}$
takes the first two coefficients of a germ $z^r(A+Cz+\cdots)$ at $z=s-1=0$ to
\[
 \binom{C'}{A'}=\frac{n_\ell}{\ell}
 N\left(\frac{(a_\ell-2)\log\ell}{n_\ell}\right)\binom CA.
\]
Indeed $P_\ell(1)=n_\ell/\ell\ne0$, and differentiation gives the upper entry. The finite Euler correction in \cite{google} preserves the order. The displayed refinement follows by the product rule. No rank theorem or leading-coefficient formula for elliptic curves is needed.
\subt{Removing one exponential}
The same unipotent matrix now acts on two \emph{orders}. Taking its negative first coordinate gives
\begin{equation}
 -e_1^\top N(-B)\binom{P_{k+4}}{P_k}=BP_k-P_{k+4}
 =BF_k-F_{k+4}=:W_k . \label{W}
\end{equation}
The sensor kills $(B,1)^\top$. Every multiple of $q^k$ is invisible. Iteration gives, for $n\ge1$,
\[
 F_k=B^{-n}F_{k+4n}+\sum_{j=0}^{n-1}B^{-j-1}W_{k+4j}.
\]
In Section 2 we prove $F_k/q^k\to0$ at fixed $c$. Hence $W_k\le C$ for all $k$ implies $F_k\le C/(B-1)$. Without this boundary value the sequence $q^k$ defeats the conclusion.
\subt{The boundary of the prime set}
We set $M_k=P_k/q^k$, form $M_{k+4}^{\rm old}$ with the cutoff $N_k$, and define $J_k=M_{k+4}-M_{k+4}^{\rm old}$. We write $(k)_j=k(k+1)\cdots(k+j-1)$, $(k)_0=1$. On the old primes we normalize the summands of $P_k$ to a probability and set $X=a\log p$. Then
\begin{equation}
 q^{-k-4}W_k=M_k\left(1-\frac{\EE X^4}{(k)_4}\right)-J_k,
 \qquad J_k\ge0. \label{shell}
\end{equation}
An empty old window contributes zero. The identity follows by dividing the weights termwise. For $g(x)=\sum_{j=0}^3 x^j/(k)_{j+1}$, the gamma operator $xg'+(k-x)g$ telescopes to $1-x^4/(k)_4$. Integrating this residual needs the incoming shell in \eqref{shell}. Dropping it gives an upper bound which can lose cancellation.

\act{02}{The pole expansion with the actual cutoff}
We use the usual continuation, functional equation and nonvanishing on $\Re s=1$ for Dirichlet functions \cite{dav}. All characters here have modulus $Q$, with principal character $\chi_0$. We set $h_2=\#\{\chi:\chi^2=\chi_0\}$, $\beta_Q=(1-h_2/d)/2$. For any strip zero at this level we set
\[
 n_\rho=\sum_\chi\ord_\rho L(s,\chi),\quad b_\rho=n_\rho/d-\ord_\rho\zeta(s),
 \qquad z_\rho=(R/(c-\rho))^4 .
\]
\textbf{Lemma 1.} For some $0<\eta_c<1$,
\begin{equation}
 f_m=\sum_{|c-\rho|\le R} b_\rho z_\rho^m-\beta_Q+O_c(\eta_c^m).
 \label{modes}
\end{equation}
The sum runs over distinct zeros. In particular $|z_\rho|<B$ and $f_m/B^m\to0$.
\subt{Proof}
We write $L'_\chi/L_\chi=D_\chi$. By character orthogonality the centered series for the von Mangoldt function outside class one is
\[
 T_Q(s)=-D_{\chi_0}(s)+d^{-1}\sum_\chi D_\chi(s)-\kappa/(s-1).
\]
Its pole at one cancels. Its residues at strip zeros are $b_\rho$, since the removed Euler factors of the principal character have zeros only on $\Re s=0$. To retain first powers, subtract
\[
 -D_{\chi_0}(2s)+d^{-1}\sum_\chi D_{\chi^2}(2s)
\]
and the series of \emph{odd} powers $p^j$, $j\ge3$, with $p>c$ and $p^j\not\equiv1\bmod Q$, weighted by $(\log p)p^{-js}$. The doubled arguments account for every even power. The odd series converges normally for $\Re s>1/3$. The even series has just the pole at $1/2$ in the closed disk, with residue $\beta_Q$ before subtraction. This is the origin of the minus sign.
 
For the resulting function we take $R^k$ times the coefficient of $w^{k-1}$ at $s=c-w$. A pole of residue $b$ contributes $b(R/(c-\rho))^k$. After removal of the finitely many principal parts in the closed disk the remainder extends to a larger disk. Cauchy's bound gives exponential decay.
 
For the deleted prime tail, $(\log x)^k x^{-c}$ decreases for $x\ge N_k$. We bound the sum by the integral from $N_k$ to infinity. With $t=\log x$ and $e^{-at/2}\le 2^{-3k}$ the scaled tail is at most
\[
 \frac{R^k}{(k-1)!}2^{-3k}\int_0^\infty t^k e^{-at/2}\dd t
 =\frac{2k}{a}\left(\frac R{4a}\right)^k .
\]
Finally $|c-\rho|\ge c-\Re\rho>a$, proving the last assertions. \hfill$\square$

\act{03}{Resolving a tie with two outputs}
Discard terms with $b_\rho=0$. Define $D=\max(\{1\}\cup\{|z_\rho|: b_\rho\ne0\})$.
The retained $z_\rho$ are distinct. Indeed $|\arg(c-\rho)|\le\arccos(a/R)<\pi/4$. Thus fourth powers cannot collide, and a real mode comes only from a real zero. Its coefficient is positive because $\zeta$ has no real zero in $(0,1)$, by the alternating series.
\subt{Theorem B}
With the common exponent in \eqref{U},
\[
 \lim_{m\to\infty}(1+U_m)^{1/(2m)}=D .
\]
When $D=1$ the outputs are bounded. When $D>1$, $U_m\to\infty$.
\fig{Phase}{The three conjugate pairs have one radius. The lengths to $B$ give the second ordering. The right panel divides by the longest length before raising to powers $0$ through $12$. The angles are illustrative, with no assertion of zeros at these points.}
\textit{Proof.}
For a mode $z$ we put $\tau(z)=(B-z)/(B+1)$. The binomial coefficients of $T^h$ have absolute sum one. A bounded remainder therefore stays bounded. When $D>1$, among $|z|=D$ we choose the largest $|\tau(z)|$. Since
$|B-z|^2=B^2+D^2-2B\Re z$, precisely one class up to conjugation remains. We denote a representative by $z_*$, possibly real, and set $s_m=D^m|\tau(z_*)|^{h_m}$. This grows exponentially because $h_m=o(m)$ and $\tau(z_*)\ne0$. All other modes are $o(s_m)$, by exponential radial separation or by a strict ratio raised to $h_m\to\infty$.
 
After division by $s_m$ the pair is a real multiple of $(1,z_*)$ of fixed nonzero magnitude, or equals
\[
 \begin{pmatrix}1&1\\z_*&\bar z_*\end{pmatrix}
 \binom{v_m}{\bar v_m}+o(1),\qquad |v_m|=|b_{\rho_*}| .
\]
In the real case the same $o(1)$ is understood. In the complex case the matrix is invertible. Thus $U_m\asymp_c s_m^2$ eventually. Taking roots proves the claim. \hfill$\square$

\act{04}{Why a surviving zero must become visible}
\subt{Positive excursions}
We consider $g_n=D^n(p_n+o(1))$, $D>1$, where $p_n=\sum_j A_j\xi_j^n$ is real with distinct unit frequencies and nonzero coefficients. We assume the coefficient of frequency $1$, if present, is positive. We set $M=\sum|A_j|$, $V=\sum|A_j|^2$. The mean over $L$ consecutive terms of $\xi^n$, $\xi\ne1$, has modulus at most $2/(L|1-\xi|)$ at every start. The mean of $p_n$ is therefore at least $-O(1/L)$, and that of $p_n^2=|p_n|^2$ is $V+O(1/L)$. From
\[
 2M\Pos{p_n}\ge p_n^2+Mp_n
\]
every sufficiently long block has a value $\ge V/(4M)$. We used this argument in our longer versions of \emph{Quartett} and \emph{Andante}. Wunderlich \cite[Thm.~4.3.4]{wun} treats a general meromorphic setting. Applying it to \eqref{modes} shows $\sup f_m<\infty$ exactly when $D=1$.
\subt{A fixed zeta zero cannot disappear at all later stages}
For a fixed $\rho=\sigma+\ii t$ with $1/2<\sigma<1$ we prove $n_\rho/d\to0$ by averaging uniformly over characters. We take $X=Q^{2/3}$, $Y=Q^{1/3}$ and put
\[
 S=\sum_{n\le X}\chi(n)n^{-\rho},\qquad
 M_\chi=\sum_{n\le Y}\mu(n)\chi(n)n^{-\rho}.
\]
In $SM_\chi-1$ all coefficients through $Y$ vanish and the support ends at $Q$. Orthogonality thus gives
\[
 \EE|SM_\chi-1|^2\ll_\rho Y^{1-2\sigma}\log^3(2Q),\qquad
 \EE|M_\chi|^2\ll_\rho1 .
\]
Indeed the squared divisor count is at most the fourfold divisor function, whose sum to $x$ is $O(x\log^3(2x))$ by three harmonic sums. Sum on dyadic blocks.
 
For nonprincipal $\chi$, $T_\chi=L(\rho,\chi)-S$ is the tail up to $Q$ followed by full periods. In each later period we subtract $(lQ)^{-\rho}$ from $(lQ+j)^{-\rho}$, $1\le j\le Q$. The difference is $\ll_\rho Q^{-\sigma}l^{-\sigma-1}$. Summing first in $l\ge1$, then using orthogonality in $j$, bounds $\EE[\ind_{\chi\ne\chi_0}|T_\chi|^2]$ by $O_\rho(X^{1-2\sigma}+Q^{1-2\sigma})$.
 
At a zero $1\le|SM_\chi-1|+|T_\chi M_\chi|$. Cauchy--Schwarz bounds the fraction of such characters by a negative power of $Q$ plus $1/d$. Jensen on circles of radii $3/2,7/4$ about $2+\ii t$ gives multiplicity $O_\rho(\log Q)$ for each nonprincipal character. Its Euler product is bounded below at the centre, and partial summation using period sums $\le Q$ bounds it by $O_\rho(Q)$ on the outer circle. The principal multiplicity is fixed and $d\ge Q/c$ by the telescoping product over all integers from $2$ to $c$. This proves the claim.
 
An off-line zero reflects to the right if necessary. Its conductor eventually divides $Q$, and $|c-\rho|<R$ eventually. For a non-zeta zero $b_\rho>0$. At a zeta zero $b_\rho$ tends to a negative integer. Conversely, on GRH only the central point can meet the disk. Together with Theorem B this proves Theorem A.

\act{05}{An arithmetic estimate for even powers}
For a fixed integer $r\ge1$, define
\begin{equation}
 A_{r,k}=\sum_{j=0}^{2r}(-1)^j\binom{2r}{j}
 \frac{(k)_{4j}}{(k)_4^j} B^{-j} F_{k+4j}.
 \label{even}
\end{equation}
\textbf{Theorem C.} At a fixed stage, $\sup_k A_{r,k}<\infty$ is equivalent to $\sup_k F_k<\infty$. Unconditionally, as $c\to\infty$, for fixed $\epsilon>0$ and $H=a\log c$,
\begin{equation}
 \sup_{\substack{4\mid k\\4\le k\le 2rH+(2r-\epsilon)a\log\log c}}
 \Pos{A_{r,k}}=o_{r,\epsilon}(1).
 \label{horizon}
\end{equation}
For the equivalence, the limiting multiplier of $z^m$ is $(1-z/B)^{2r}$. It never vanishes in \eqref{modes}, and is positive at real modes. Section 4 applies, since for fixed $r$ the coefficient errors are $O_r(1/k)$ relative to the dominant scale.
\fig{Kernel}{The probability density of $Y\sim\Gamma(40,1)$ and its product with $(1-Y^4/(40)_4)^2$, each with its own vertical scale. The vertical line marks the exact zero. The area of the second density is $(44)_4/(40)_4-1$.}
\subt{Why the cuts can stay}
We define the measure $\nu$ by placing mass $(\log p)/p$ at each admissible $\log p$ without an upper cutoff. We write $h_k(t)=a^kt^{k-1}e^{-at}/(k-1)!$ for $t>0$, $z=(at)^4/(k)_4$. In $q^{-k}A_{r,k}$ the uncentered integrand against $\nu$ is
\[
 h_k(t)\sum_{j=0}^{2r}(-1)^j\binom{2r}{j}z^j\ind_{t\le\log N_{k+4j}} .
\]
Its centering is $-\kappa\EE(1-Y^4/(k)_4)^{2r}\le0$, for $Y\sim\Gamma(k,1)$. Through the first cutoff the sum equals $(1-z)^{2r}$. Beyond it, $z\ge(6k\log2/(k+3))^4>16$, so the absolute value of every partial sum is at most $(1+z)^{2r}\le(17/15)^{2r}(1-z)^{2r}$. This estimates the original moving windows directly from above.

\act{06}{The range of the estimate}
\subt{A local sieve bound}
For $\delta=a^{-1/2}$ and $X=e^v\ge c$, $\nu((v,v+\delta])\le13\delta$.
To verify this we set $z_0=\lfloor X^{1/8}\rfloor$, $G=\sum_{j\le z_0}\mu(j)^2/\varphi(j)$, $y_j=\mu(j)/(G\varphi(j))$, and $\lambda_i=i\sum_{i\mid j,\ j\le z_0}\mu(j/i)y_j$.
M\"obius inversion gives $\lambda_1=1$ and $\sum_{j\mid i}\lambda_i/i=y_j$, where all indices are at most $z_0$. For squarefree $i$,
\[
 |\lambda_i|=\frac{i}{G\varphi(i)}
 \sum_{m\le z_0/i,\ (m,i)=1}\frac{\mu(m)^2}{\varphi(m)}\le1
\]
by adjoining all divisors of $i$ to each $m$. Other weights vanish. Grouping the harmonic sum by radical gives $G\ge\log(z_0+1)\ge v/8$. Expanding $(\sum_{i\mid n}\lambda_i)^2$ over $(X,Xe^\delta]$ gives a prime count at most $X(e^\delta-1)/G+z_0^2$, since $\sum_{i,j}\lambda_i\lambda_j/[i,j]=\sum_j\varphi(j)y_j^2=1/G$. Multiplying by $v/X$, we obtain at most
$8(e^\delta-1)+ve^{-3v/4}\le(16(\sqrt e-1)+4/e)\delta<13\delta$.
Taking consecutive cells from $\log c$ and bounding each supremum by its average plus variation gives
\[
 \int |f|\dd\nu\le13(\|f\|_1+\delta\|f'\|_1).
\]
\subt{Moment bounds and the two ends of the range}
For $Y\sim\Gamma(k,1)$ and $D_Y=1-Y^4/(k)_4$, $\|D_Y\|_p\ll_p k^{-1/2}$ for every fixed $p\ge1$. We write $Y$ as a sum of $k$ independent unit exponentials. In a centered moment of order $2l$ at most $l$ distinct indices occur in surviving terms. Thus $\|Y-k\|_{2l}=O_l(\sqrt k)$. We factor $1-(Y/k)^4$ and apply H\"older and $(k)_4/k^4=1+O(1/k)$.
 
For $f(t)=h_k(t)(1-z)^{2r}$ this yields $\|f\|_1\ll_r k^{-r}$ and
\[
 \frac{\|f'\|_1}{a}\le
 \frac{\|D_Y\|_{4r}^{2r}}{\sqrt{k-2}}+
 \frac{8r\|Y^3\|_2\|D_Y\|_{4r-2}^{2r-1}}{(k)_4}
 \ll_r k^{-r-1/2}.
\]
Here $\EE((k-1)/Y-1)^2=1/(k-2)$. Section 5 now gives
$\Pos{A_{r,k}}\ll_r q^k k^{-r}(1+\sqrt{a/k})$.
For $k\ge H/2$ we use $q^k\le e^{k/(2a)}$. The upper envelope $e^{k/(2a)}k^{-r}$ is increasing there for large $c$, and at the right endpoint is $O_r((\log c)^{-\epsilon/2})$.
 
For $k\le H/2$ we drop the negative terms of the prime sum and the nonpositive centering. Each density $h_{k+4j}$ on $t\ge\log c$ is bounded by $2^{k+8r}e^{-H/2}$ times the corresponding density of rate $a/2$. Its cell bound costs $O(1+\sqrt a)$ by the preceding derivative estimate for the density alone. The result is $O_r((1+\sqrt a)c^{1/4} e^{-(1-\log 2)H/2})=o(1)$. \hfill$\square$

\act{07}{From signed arithmetic to Dirichlet GRH}
\textbf{Theorem D (external inputs).} The two arithmetic inputs below imply Dirichlet GRH by a positive integral of fourth-step moments. Here the modulus $Q=c!$, $c\ge11$, stays fixed while the real centre $u$ varies.
 
We take a prime $\ell$ in the class $Q/2-1\bmod Q$, so $\ell\equiv7\bmod8$. This class is a unit since its square is $1\bmod Q$. We put $\omega(n)=(n/\ell)$ and
\[
 w(n)=\ind_{n\equiv1\bmod Q}\Lambda(n)(1-\omega(n)),\qquad
 L_w(s)=\frac1d\sum_\chi(D_{\chi\omega}(s)-D_\chi(s)).
\]
Here the twisted characters are taken modulo $Q\ell$. For $\Re s>1$ this is $\sum w(n)n^{-s}$. We write $L_w(s)=1/(d(s-1))+C_0+1/d+O(s-1)$ at one. We set
\[
 A(x)=\sum_{n\le x}w(n)(1/n-1/x)-(\log x)/d-C_0 .
\]
\textbf{Inputs.} For $\beta=1/2+8\epsilon$, $0<\epsilon<1/100$,
(i) for each such $\ell$, $A(x)\le x^{\beta-1}$ eventually, since $18480\mid Q$,
and (ii) at any finite height one can choose one such $\ell$ so all twists are nonzero for $\Re s\ge\beta$ up to that absolute height. In the \href{https://github.com/lsernau/grh-lean/tree/72fead102f663d5c7a407964a13dc0cf9d977207/grh-compact}{compact edition of \texttt{grh-lean} (commit \texttt{72fead10})}, these are \texttt{eventually\_primeError\_le\_rpow} and \texttt{exists\_entireL\_quadTwist\_ne\_zero}. The pole subtraction in $C_0$ agrees with \texttt{logDerivMean} there.
 
\textit{Proof.} We fix $u\ge c$, $b=u-\beta$, $a_u=u-1$, $B_u=(b/a_u)^4$. We apply (ii) up to height $u$. By integrating each atom, initially for $\Re s>1$,
\[
 \Phi(s)=\int_0^\infty A(e^v)e^{(1-s)v}\dd v
 =\frac{L_w(s)}{s(s-1)}-\frac{1}{d(s-1)^2}-\frac{C_0}{s-1}.
\]
Thus $s=1$ is removable. At a pole in $|u-s|\le b$ the residue is $n_\rho/(d\rho(1-\rho))$. It is positive at real poles. Conjugate poles have conjugate residues. Differentiate under the integral at $u$ using $A(e^v)=O(1+v^2)$ and define
$G_k=b^k[w^{k-1}]\Phi(u-w)$, where $w$ in coefficient extraction is a formal variable. With $\gamma_k=(k+4)_4/(k)_4$ one has exactly
\[
 G_k-\frac{2G_{k+4}}{B_u}+\frac{\gamma_kG_{k+8}}{B_u^2}
 =\frac{b^k}{(k-1)!}\int_0^\infty v^{k-1}e^{-a_uv}A(e^v)
 \left(1-\frac{(a_uv)^4}{(k)_4}\right)^2\dd v .
\]
Input (i) bounds the right side above by $C(1-2/B_u+\gamma_k/B_u^2)$ for all $k$, enlarging $C$ on a compact interval. An interior pole would yield growing positive peaks as in Sections 2--5 with limiting factor $(1-(a_u/(u-\rho))^4)^2$. Here $|\arg(u-\rho)|\le\arccos(a_u/b)<\pi/4$. The fourth powers stay distinct, and the multiplier could vanish only at the removable point one. This contradicts the bound. For any proposed right-hand strip zero we first choose $\beta<\Re\rho$, then $u$ so large that $|u-\rho|<u-\beta$. Raising the level and reflecting as in Section 4 finishes the proof. \hfill$\square$

\act{08}{What transfers between the three scores}
\subt{Quartett and the stopping equation}
In our notation for \emph{Quartett}, $Q$ is the admissible modulus and $d_0$ the auxiliary prime. By \cite[Eq.~(12)]{quart}, the endpoint relation reads
\[
 R_{d_0,Q}(x)=\frac{r}{a_0 S}+R_{d_0,Q}(x_1)
                 -\frac{T_0}{S}R_{d_0,1}(x_1).
\]
Even when $r$ has a one-sided bound, the subtracted endpoint requires a lower bound or control of the combination. Input (i) in Section 7 includes this work. The endpoint atom at $n=x$ has zero weight. In contrast, the new prime shell in \eqref{shell} has a mass and a sign.
\subt{Opera and a change of centre}
We retain $Q=c!$ and set $R_0=R+1$. The first-power functions for class one and for the total population are
\[
 V(s)=\frac1{s-1}-d\sum_{p\equiv1\bmod Q}\frac{\log p}{p^s},
 \qquad G(s)=\frac1{s-1}-\sum_{p>c}\frac{\log p}{p^s}.
\]
Their difference $V/d-G$ is the centered first-power function of Section 2. In \emph{Opera} \cite[Eq.~(3)]{opera} we obtained $D_O(w)=\sum d^O_jw^j=V(c+1-R_0w)+E_O(w)$, with $d^O_j$ the increments of the signed prefixes. The error restores terms subtracted past the cut, so its coefficients are nonnegative. Explicitly, with $\beta_0=c/2$,
\[
 [w^j]E_O=d\sum_{\substack{p\equiv1\bmod Q\\p>X_j}}
 \frac{\log p}{p^{c+1}}\frac{(R_0\log p)^j}{j!},\qquad
 X_j=1+\left\lceil
 \left(\frac{d(j+1)}{\beta_0^2}(R_0/\beta_0)^j\right)^{1/\beta_0}\right\rceil .
\]
For $j=k-1$, $\theta(z)=(1+Rz)/R_0$, let $L_k$ be the omitted positive tail of $P_k$. Taylor expansion around $w=1/R_0$ gives
\[
\begin{split}
 F_k={}&\frac{R_0}{d}\sum_{i\ge0}\binom{j+i}{j}
 \left(\frac R{R_0}\right)^{j+1}R_0^{-i}\,d^O_{j+i}\\
 &-R[z^j]G(c-Rz)-\frac R d[z^j]E_O(\theta(z))-L_k.
\end{split}
\]
The series is legitimate since the original Dirichlet expansion is analytic near $w=1/R_0$ and throughout $|w|<c/R_0$. An elementary integral bound gives convergence of $E_O$ there as well. The weights on $d^O$ sum to one. The total-population channel is essential. On GRH our slope $\lambda^O=(n_{1/2}+h_2/2)/R_0$ from \emph{Opera} \cite{opera} gives a consistency check
\[
 \lim_{m\to\infty} f_m=\frac{R_0\lambda^O}{d}-\frac12
\]
directly from Lemma 1, using $\zeta(1/2)\ne0$.

\act{08a}{A test using only two adjacent prime intervals}
The finite window in our \emph{Quartett} (extract I, Appendix A.3, (A4)) suggests a second test. We change from a twisted prime-power remainder to exactly the first powers in \eqref{def}. The sign below belongs to this complement. For $t>0$ we set
\[
 K(t)=(t-1)_+-\tfrac32(2t-1)_++\tfrac12(4t-1)_+
 =\begin{cases}
 2t-1/2&1/4<t\le1/2,\\
 1-t&1/2<t<1,\\
 0&\text{otherwise}.
 \end{cases}
\]
We define $Y_c(x)=\sum_{p>c,\ p\not\equiv1\bmod Q}(\log p) K(x/p)-\kappa x\log 2$.
Only $x<p<4x$ matters. The weight peaks at $2x$. In the combination of dilates, the coefficients $1,-3/2,1/2$ annihilate both a constant and a linear function of $x$.
\subt{Theorem E}
Dirichlet GRH is equivalent to finiteness of the following integral at arbitrarily large fixed stages.
\[
 \int_1^\infty \Pos{Y_c(x)}^3\,x^{-3/2-1/c}\,\frac{\dd x}{x}<\infty .
\]
\textit{Proof.} The kernel transform $K^*(s)=\int_0^\infty K(t)t^{-s-1}\dd t$ is entire. Integrating the three ramps first at $\Re s>1$ gives
\[
 K^*(s)=\frac{(2^s-1)(1-2^{s-1})}{s(1-s)}
 =\int_0^{\log 2} e^{sv}\dd v\int_0^{\log 2}e^{(s-1)w}\dd w .
\]
It is nonzero inside the strip, positive at real points and equals $\log 2$ at one. Since $p>c\ge5$, there is no lower-endpoint error. The Mellin transform of $Y_c$ on $[1,\infty)$ is
$K^*(s)V_*(s)-\kappa(\log2)/(s-1)$, where $V_*$ denotes the uncentered prime series from Section 2. At one the pole cancels. In $\Re s>1/2$ the residues are $K^*(\rho)b_\rho$.
 
We set $\alpha=1/2+1/(3c)$, $b=c-\alpha$. The assumption is $\Pos{Y_c(e^v)}e^{-\alpha v}\in L^3(0,\infty)$. The $b^k$-scaled Taylor reading of order $k-1$ at $c$ is its signed counterpart integrated against the gamma density $g(v)=b^k v^{k-1}e^{-bv}/(k-1)!$. Here we substitute $x=e^v$ and expand at $s=c-w$. Its integral from above is bounded by H\"older since $\|g\|_{3/2}\le b^{1/3}$ by $\int g=1$ and $g\le b$. Sections 2 and 4 exclude visible poles in $|c-s|<b$. Every fixed right-hand strip zero would eventually be visible there by Section 4.
 
Conversely, on Dirichlet GRH the prime number theorem in fixed progressions gives the complement count with weights $\log p$ as $\kappa x+O_c(\sqrt{x}\log^2(2x))$ \cite{dav}. Partial summation costs bounded variation and the main integral is $xK^*(1)$. The remaining integral is dominated by a constant times $\int_1^\infty x^{-1/c}\log^6(2x)\dd x/x$. \hfill$\square$
\act{09}{The quantifier that survives all finite tests}
\subt{A change of amplitude on the same primes}
The following countermodel tests whether the support, the entrance order and all fixed-order bounds of Section 5 suffice. It changes exactly the prescribed prime weights, hence makes no claim about zeros of the original functions. We multiply every prime summand by $1+p^{-1/4}/20$, retaining the original centering.
 
The local sieve estimate still holds because $1.05(16(\sqrt e-1)+4/e)<13$. The proof of \eqref{horizon} goes through for each fixed $r$. The limiting mass remains $\kappa$. Indeed, if $V_*(s)=\sum_{p>c,\ p\not\equiv1\bmod Q}(\log p)p^{-s}$, the new centered transform adds $V_*(s+1/4)/20$. It has a pole of residue $\kappa/20$ at $3/4$. The original residue there, if present, is nonnegative. No other shifted nontrivial pole can reach $\Re s=3/4$.
 
The same disk expansion still applies. Any extra real poles from shifting right-hand strip zeros to the left have positive residues. Their directions remain distinct, and the new pole at $3/4$ yields a radius strictly between $1$ and $B$. Therefore positive excursions are unbounded at every fixed stage. This countermodel passes all the expanding ranges for fixed $r$. It fails the infinite-row test.
\subt{What would suffice from the prime weights alone}
For one fixed $r$, it suffices to prove on cofinally many fixed $c$ that arbitrarily late, arbitrarily long runs obey one common upper bound for $A_{r,k}$. Indeed the proof in Section 4 forbids such runs for any $D>1$. Alternatively, a bounded subsequence of the observable $U_m$ suffices. Neither assertion requires locating unknown phases.
 
The forward estimate in Section 6 costs $q^k k^{-r}$ and constants depending on $r$. Sending $r$ to infinity inside that estimate would also change the multiplier used to detect poles. The normalization of Section 3 controls absolute input errors for growing orders, but it does not supply an upper bound for the underlying outputs. The local estimate (W) in the Addendum supplies the missing control from a separate input.
\subt{Why even powers matter}
An upper bound on a signed error can be integrated against a nonnegative test. The first shear has a sign-changing kernel. Squaring the residual inserts the coefficient $\gamma_k$, which differs from one for every finite $k$. Setting it to one would introduce negative weights near the zero of the residual. This is precisely where a direct reuse of the signed external inequality would fail.

\act{10}{Parallel developments and the scope of the claims}
\subt{The block argument}
The two-window Mellin factor in Section 8a is also found in the appendix to \emph{The Sign a Zero Would Force}, (A4). In the extended \emph{Quartett}, pp.~17 and 19, a late-block criterion is paired with a bounded-gap return argument. In Appendix O.2c, p.~57, the first two moments are taken on consecutive windows. In \emph{Andante}, p.~14, (20), a fixed-length positive block estimate is proved uniformly in a common weight. The extracts are indexed in the accompanying materials. Our public exposition \cite{quart} has a different scope. All steps needed here are proved in the text.
 
Wunderlich's parallel development \cite[Thms.~4.3.4 and 4.8.8]{wun} treats one-sided short blocks for general meromorphic functions and separates equal distances by varying centres. The first theorem recovers both signs in the absence of a leading positive-axis pole. In Section 4 we allow a constant phase of favorable sign. In Section 3 we keep the centre fixed and order coincident radii by a second modulus. Adriazola \cite[Thm.~2.4]{adr} uses fixed blocks after isolating one dominant conjugate pair.
\subt{The interval argument}
In \emph{Opera} \cite[\S29]{opera}, the construction of our prime windows and cutoffs is distinguished from the interval comparison. Liu's parallel work treats interval comparison and Laplace convergence \cite[Thm.~2.1 and Lemma~3.1]{liu}. In \emph{Opera} the two-interval case is used as an arithmetic input. Its local consequence is applied in the Addendum. Irrational residue separation occurs both in Liu \cite[Thm.~12.3]{liu2} and in our argument \cite[\S16]{opera}. Here we use rational coefficients on residue classes in Sections 1--6. Section 7 uses a separate signed estimate, stated there as input (i). Liu \cite[Props.~46.2, 47.1]{liu0} also gives an argument using a twist and a prime remainder. We do not derive Liu's height estimates.
\subt{A comparison with signed determinants}
Scott's number-field determinant \cite[Cor.~12.3]{scott} uses the number of degree-one primes above an unramified $p$. In the cyclotomic case translation on the regular group fixes $d$ points for $p\equiv1$ and zero otherwise. The mean number of fixed points of the square is $h_2$, by finite abelian duality. This gives the identity channel and the same quadratic count as in Section 8. The required corrected sign does not follow from positivity of a Gram matrix alone.
 
After filtering as in Section 3 we set $g_j=(T^{h_m}f)_{m+j}$ for $0\le j\le2$. A related statistic is $2g_1^2-g_0g_2$. With one surviving conjugate pair and $\theta=\arg z_*$, division by $D^2s_m^2$ yields
$4|b_{\rho_*}|^2(\cos^2\psi_m+\sin^2\theta)+o(1)$ for some phase $\psi_m$, by the cosine addition law. A single real mode gives $b_{\rho_*}^2+o(1)$. The two-output norm avoids needing a third reading.

\act{11}{Finite readings and reproducibility}
\fig{Readings}{Actual rows at $Q=11!$ and $17!$. The horizontal axis is $k$. Solid lines join the computed $F_k$, dashed lines the corresponding $W_k$. Interpolation has no role in the test. The endpoints shown are determined by the computational budget.}
\textbf{Example.} At $c=11$, $m=2$, $h=2$, the input orders are $8,12,16,20$. With $B=(21/20)^4$ the two rows are
\[
 g_j=\frac{B^2 f_{2+j}-2B f_{3+j}+ f_{4+j}}{(B+1)^2},\qquad j=0,1.
\]
The observed values are $g_0\simeq0.0084953261$, $g_1\simeq0.045287335$ and $U_2\simeq0.0021231133$. These are finite evaluations. An absolute input perturbation of at most $\Delta$ per row changes $\sqrt{U_m}$ by at most $\sqrt2\Delta$, by the absolute row sum and the reverse triangle inequality. Relative conditioning can still deteriorate near zero.
 
\textbf{Computations.} The C++ driver encloses positive sums by directed 192-bit MPFR operations, with exact rational scales. Rust supplies the residue filter and calls a short assembly sieve. Three quantities per triple are tested independently by 72-digit decimal summation. The exact rational propagation of the displayed intervals yields 13 complete pairs from 29 triples. The two methods for evaluating $T^h$ agree. The intervals depend on the arithmetic libraries, compiler and implementation.
 
\textbf{Formal scope.} \texttt{Shear.lean} checks the contraction of iterated filters, removal, recovery given the terminal condition, and the square identity with order preservation, and the tent formula of Section 8a. \texttt{External.lean} proves the all-character strip statement by a separate formal route through the upstream Landau implication, using the arithmetic prefix ending at line 167 of \texttt{New/Main.lean}. The environment check excludes \texttt{New.grh}. This check reuses the compiled dependencies of the \texttt{grh-lean} edition cited in Section 7. It does not formalize Theorems A--C, E or the new moment proof of D. The proof of D and the Lean route share the same arithmetic input. The Addendum is proved on paper.
 
\textbf{Reading the result.} Restricting to modulus one gives the classical Riemann hypothesis. Our contribution concerns detection, conditioning and transfer. A derivation from the Andante weights alone would still require the tail estimate of Section 9. The cubic integral in Section 8a is an alternative target.

\clearpage
\pdfbookmark[1]{References and source comparisons}{ref}
{\LARGE Further comparisons}\par\medskip
\textbf{What can be recovered from normalized weights?}
For a nonempty finite window, the bounded variable $X$ in \eqref{shell} falls within the setting of Lara Benitez \cite[Thm.~1.1]{mmse}. Reflection through zero alone preserves the raw fourth moment. Translation, including reflection about an unspecified centre followed by reflection through zero, can change it. Normalization discards the total mass. Formula \eqref{shell} needs that mass and the next shell as well.
 
\textbf{Which averages?} Hong's discrepancy theorem \cite{hong} concerns dilations of sequences of unit vectors. In Section 4 we average over contiguous intervals and fix the frequencies beforehand. A change to a progression of step $l$ could turn a nonconstant phase into a constant. Wakid's signed sieve \cite[Thms.~1.1--1.3]{wakid} addresses a different frequency sum with arithmetic coefficients. Our geometric bound applies after the finite pole expansion, with constants dependent on the gaps between phases.
 
\textbf{Testing mode count.} For $p_m=\sum_{j=1}^t a_j\xi_j^m$ the factorization of a Hankel matrix by a Vandermonde matrix and its transpose yields
\[
 \det(p_{m+i+j})_{0\le i,j<t}=
 \prod_{j=1}^t(a_j\xi_j^m)\prod_{i<j}(\xi_j-\xi_i)^2 .
\]
Taylor \cite{tay} uses Hankel minors for exact vanishing modulo primes. Here the identity detects finite rank. The sign of a real excursion still needs Section 4.
\begingroup\small
\bibliographystyle{unsrt}
\bibliography{Andante}
\endgroup
\act{Addendum}{From local control to every prime window}
\subt{Theorem F}
We fix $c\ge5$ and retain the notation of \eqref{def}. For each reduced class $l$ modulo $Q$, let
\[
 \mu_l=\sum_{\substack{p\nmid Q,\ r\ge1\\p^r\equiv l\bmod Q}}
   (\log p)p^{-r/2}\delta_{r\log p}-d^{-1}e^{t/2}\dd t\qquad(t\in\RR).
\]
The following local estimate is assumed for $y\in\RR$ and $g\in C_c^2(\RR)$ supported in $[-1,1]$,
\[
 \left|\int g(t-y)\,\dd\mu_l(t)\right|\le B_Q\|g\|_{C^2}. \tag{W}
\]
Then $\sup_{4\mid k,\ k\ge4}|F_k|<\infty$ at this fixed stage, with the original cutoffs $N_k$. If (W) holds at arbitrarily large fixed stages, Dirichlet GRH follows by Theorem A.

\subt{Proof}
For $k\ge4$ we set $j=k-1$, and $\psi_k(t)=R\ind_{t>0}e^{-Rt}(Rt)^j/j!$. Its zero extension is $C^2$ and has three integrable weak derivatives. For $g_j(u)=e^{-u}u^j/j!$ on $u>0$ we have $g'_j=g_{j-1}-g_j$ for $j\ge1$ and $\|g_j\|_1=1$. Hence $\|\psi_k^{(i)}\|_1\le(2R)^i$ for $0\le i\le3$. No atom at zero occurs in these derivatives, including when $j=3$.

We choose a smooth $\eta$ supported in $[-1,1]$ whose integer translates sum to one. The supremum of an absolutely continuous function on a unit interval is bounded by the integral of its absolute value plus its total variation. The product rule and finite overlap therefore give
\[
 \sum_{m\in\mathbb Z}\|\eta(\cdot)\psi_k(m+\cdot)\|_{C^2}
 \le C_\eta\sum_{i=0}^3\|\psi_k^{(i)}\|_1\le C_\eta\sum_{i=0}^3(2R)^i .
\]
Each integral is absolutely convergent at fixed $k$. Applying (W) before summing and using $\int \psi_k(t)e^{t/2}\dd t=q^k$ yields
\[
 \sum_{\substack{p\nmid Q,\ r\ge1\\p^r\not\equiv1\bmod Q}}
  (\log p)p^{-r/2}\psi_k(r\log p)=\kappa q^k+O_c(1).
\]
Positivity alone gives the upper bound by retaining $r=1$, $p\le N_k$. For the reverse bound the omitted first powers cost at most $(2k/a)(R/(4a))^k$ by Section 2. At $r=2$ the mass on each unit interval in $2\log p$ is $O(1)$ by Chebyshev's bound. Summing the local suprema of $\psi_k$ costs at most $1+2R$. For $r\ge3$ the total mass is finite by comparison with $\sum_{n\ge2}(\log n)n^{-3/2}$, and $\|\psi_k\|_\infty\le R$. Thus the retained sum is $P_k=\kappa q^k+O_c(1)$, as claimed.\hfill$\square$

\subt{Provenance of the arithmetic input}
In \emph{Opera} \cite[\S\S11--13]{opera}, (W) is obtained from the two-interval specialization of Liu's comparison \cite[Thm.~2.1]{liu}. The continuous density is taken on the entire real line before convolution. The signed estimate and twist selection of Section 7 are bypassed. The proof from (W) uses no zero-line assertion. The interval comparison itself is required for this route.

\end{document}